\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Supporting chords of spatial maximizers]{The endpoint chord of a spatial hull volume maximizing path lies on the hull boundary}
\begin{abstract}
For a spatial path of prescribed length maximizing convex
hull volume, the two endpoints lie on a common supporting
plane. Neither end can have a straight initial interval.
The proof uses separate homotheties of two terminal pieces.
In the absence of a common supporting plane, the changes
of volume add and the one-variable volumes are convex.
A length transfer would then preserve the maximum, forcing
equal normalized tangent second moments on arbitrarily
short terminal intervals. We also give a version for
rectifiable trees.
\end{abstract}
\maketitle

\section{The supporting chord}
Let $W(E)=6\vol_3(\conv E)$ in $\R^3$.
Consider first the maximum over rectifiable paths of
traversal length one, as in Zalgaller's problem
\cite[II.4]{K}. By the height theorem of \cite{Height}
each maximizing path, parametrized by arclength,
is a Lipschitz graph over its endpoint chord, with
height strictly increasing from one endpoint to the other.

\begin{theorem}\label{path}
For every maximizing path the endpoint chord lies on
the boundary of the convex hull. Neither end has a
positive straight initial interval. In particular no
finite polygonal path attains the unrestricted maximum.
\end{theorem}

Thus in coordinates $(X(h),h)$ with the chord on the
height axis we may take $X$ in a closed half-plane
through zero. The path need not be assumed to have
nonnegative increasing determinants. The argument does
not establish that property or the sharp volume.

We will also consider the maximum over compact connected
sets of Hausdorff length one, with the two problems
treated separately. An embedded finite tree below has
rectifiable arcs. On both types of maximizers one has
\begin{equation}\label{iso}
                   \int U U^t\,ds=I/3
\end{equation}
for the unit tangents $U$, by differentiating the
volume divided by cubed length under linear maps as in
\cite{Strain}. In the tree problem this applies even
to an abstract realization of total length one with
maximal volume. Indeed its image has length at most the
sum of the arc lengths after every linear map, which
suffices for stationarity of that quotient.

\section{Straight terminal intervals}
Suppose a maximizing path starts with a maximal positive
straight interval from $p$ to $q$. The path has positive
hull volume, so it continues. Height is strictly increasing
and the lowest point $p$ is exposed. There must be
extreme points at $q$ or arbitrarily soon after it.
Otherwise replacing a small interval around $q$ by its
chord would preserve the hull and strictly shorten the
path. Here every extreme point belongs to the compact
path image.

Sample the path at $p,q$ and at an extreme point $z_j$
at or just above $q$, chosen to converge to $q$, as
well as on a mesh tending to zero. In the sample hull
all vertices no higher than $z_j$ induce a connected
graph, since every vertex other than the lowest has
an edge going down by the polytope tangent cone.
All vertices in this graph except $p$ lie on the path
between $q$ and $z_j$, as the segment interior is not
extreme. Hence there is a hull edge from $p$ to a point
tending to $q$. Taking limits of its supporting planes
gives a supporting plane through $p,q$. This contradicts
the boundary bending lemma of \cite{Ends}, which applies
to paths. Reverse the traversal for the other end.

\section{Two local facts about volume}
For a finite or compact set $A$ and a point $a\in A$
write $A_\lambda=a+\lambda(A-a)$.

\begin{lemma}\label{convex}
For a compact fixed set $C$ containing $a$,
$W(A_\lambda\cup C)$ is convex in $\lambda>0$.
\end{lemma}
\begin{proof}
First use finite sets. Translate $a$ to zero and fix a
positive reference scale. Cone each boundary triangle
to zero at that scale. Discard zero-volume tetrahedra.
The remaining tetrahedra have disjoint open direction
cones, since an interior ray exits the hull at a unique
point. This works also when zero is on the boundary.
On changing the scale, the vertex rays do not change,
and each tetrahedron still lies in the new hull.
If a vertex occurs with both labels choose either at
the reference scale. The new sum of six times volumes is
a polynomial with nonnegative coefficients in the scale
ratio, of degree at most three. It bounds the desired
function from below with equality at the reference
scale. The zero polynomial works at a degenerate
reference hull. The supremum of these convex lower
bounds proves convexity. Take finite nets including
the centre and pass to the pointwise limit.
\end{proof}

\begin{lemma}\label{add}
Let $A,B,C$ be compact with full-dimensional hull of
their union. Suppose no supporting plane of this hull
meets both $A$ and $B$. For $a\in A\cap C$, $b\in B\cap C$
put $F(\lambda,\eta)=W(A_\lambda\cup B_\eta\cup C)$,
scaling $B$ about $b$. In a neighbourhood of $(1,1)$,
\[
 F(\lambda,\eta)+F(1,1)=F(\lambda,1)+F(1,\eta).
\]
\end{lemma}
\begin{proof}
By compactness, absence of a common supporting plane
persists on a small closed rectangle of positive scales,
including for all sufficiently close approximations of
the three labelled sets in Hausdorff distance. Otherwise
take converging normals, contact points and scales
tending to one. The same argument keeps the hull
full-dimensional.

Approximate by finite sets with labels perturbed into
general position at $(1,1)$, allowing even duplicated
sites to be separated, with the centres of the two
homotheties fixed. The approximating sets need not
contain the centres for this argument. No four-site
determinant polynomial is identically zero. For a generic
fixed $\lambda$, all quadruples using only $A,C$
are noncoplanar. At this $\lambda$ any triangle of the
hull incident with $A$ has vertices only in $A,C$.
Its status as a supporting triangle is independent of
$\eta$ on the rectangle. Indeed if it supports the
$A,C$ sites, the other sites must all be strictly inside
its half-space when it is a facet. To change status
some $B$ site would first reach this supporting plane,
which is excluded.

The partial derivative in $\lambda$ is consequently
independent of $\eta$ at generic pairs of scales. Only
triangles incident with $A$ can contribute to the
derivative of the oriented determinant sum. For each
generic fixed $\eta$ the function in $\lambda$ is
continuous piecewise polynomial with finitely many
breaks, by signs of the four-site determinants.
Integration and continuity, comparing first generic
values of $\eta$, give the identity throughout the
rectangle. Pass to the limit to prove the lemma.
\end{proof}

\section{Transfer and rigidity}
Let $A,B$ be the two closed terminal pieces of a
maximizing path, or any two terminal pieces of a
maximizing tree before their first junctions, with
respective lengths $r,s>0$. Use their attachments
to the remaining compact piece $C$ as centres.
Suppose their supporting planes are disjoint in the
sense of Lemma~\ref{add}. For sufficiently small signed
$t$ scale by $1+t/r,1-t/s$ respectively. Total length
remains one. By Lemmas~\ref{add} and \ref{convex},
the volume is convex in $t$ near zero. It attains a
maximum there, so it is constant for small $|t|$.

Apply \eqref{iso} to these scaled configurations. A
homothety multiplies the tangent second moment integral
by its ratio. Subtracting the equation at zero gives
\begin{equation}\label{transfer}
       \frac1r\int_A UU^t\,ds=\frac1s\int_B UU^t\,ds .
\end{equation}
If two terminal points have no common supporting plane,
compactness gives the same absence for all sufficiently
short choices of the two pieces. Thus each average is
a common constant matrix for all small lengths.
Differentiation of the integral shows that $UU^t$
equals this matrix almost everywhere on both ends.
Each end therefore lies on a line, with the two lines
parallel. On a path strict height increase fixes the
orientation, and on an embedded tree injectivity does.
For the path this contradicts Section 2, proving
Theorem~\ref{path}.

\begin{corollary}
On a maximizing embedded finite tree in the connected-set
problem any two leaves either share a supporting plane
or have parallel straight initial segments. If the
arc tangents have bounded variation, the latter
segments continue all the way to the first junctions.
\end{corollary}
\begin{proof}
The first assertion is \eqref{transfer} with the
preceding differentiation. The last is the straight-end
result of \cite{Ends}.
\end{proof}
For comparison, \cite{Leaves} gives a choice of tree
with pairwise supporting planes. The transfer applies
to any maximizing embedded finite tree.

The file \texttt{Item20EndLink.lean} checks the cone
polynomial inequalities, simultaneous transfer algebra,
moment equality and supporting scalar identities.
The geometric arguments and theorems are written proofs.

\end{document}